\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[left=28mm,right=28mm,top=27mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{152D45}
\definecolor{sea}{HTML}{006660}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  pdfauthor={Wanfeng Wang},pdftitle={Complete metrics of positive scalar curvature on interiors of compact three-manifolds}]{hyperref}
\newtheorem*{mainB}{Theorem B (classification)}
\newtheorem*{mainA}{Theorem A (obstruction on one end)}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Sc}{\operatorname{Scal}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\gr}{\nabla}
\newcommand{\Hess}{\nabla^2}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\sffamily\color{sea} RESEARCH DRAFT \quad $\cdot$ \quad 15 DECEMBER 2026}\\[11pt]
{\LARGE\bfseries\color{ink} Complete metrics of positive scalar curvature\\[3pt]
on interiors of compact three-manifolds\par}
\vspace{7pt}
{\large Wanfeng Wang\par}
\end{center}
\begin{abstract}
We classify the compact connected orientable three-manifolds with
nonempty boundary whose interiors admit complete metrics of positive
scalar curvature. They are precisely the interior connected sums of
spherical space forms, copies of $S^2\times S^1$, balls and solid tori,
with at least one summand with boundary. The key obstruction concerns
a single end. If $\Sigma_g\times[0,\infty)$ is complete towards infinity
and has nonnegative scalar curvature outside a compact set, then
$g\leq1$. For $g\geq2$ the topology of harmonic level surfaces would
force the Dirichlet energy of harmonic functions on nested compact regions to
decrease at a uniform positive rate.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.}
Primary 53C21; Secondary 57K30, 31C12.\par}

\section{Introduction}
A closed connected orientable three-manifold admits a metric of
positive scalar curvature precisely when it is a connected sum of
spherical space forms and copies of $S^2\times S^1$
\cite[Theorem~1.1]{BBMM}. We obtain a corresponding classification
for interiors of compact connected orientable three-manifolds with nonempty
boundary. Completeness and pointwise positivity allow exactly two
additional summands in the compact manifold, the ball and the solid
torus.

The main issue is to control the genus of a boundary component using
only the geometry of its end. You and Zhang
\cite[Theorem~1.2]{YouZhang} proved that a handlebody whose interior
carries a complete metric of nonnegative scalar curvature has genus at
most one. A collar end can always be capped by a handlebody, but the
curvature inequality need not extend over the cap. Theorem~A gives
the genus bound directly on the end, with no curvature assumption on
the compact core.

Write $\Sigma_g$ for the closed connected orientable surface of genus
$g$. A metric on $E=\Sigma_g\times[0,\infty)$ is \emph{complete towards
infinity} if every locally piecewise smooth curve escaping all compact
subsets of $E$ has infinite length. The product describes the smooth
manifold only.

\begin{mainA}
If a smooth Riemannian metric on $E=\Sigma_g\times[0,\infty)$ is
complete towards infinity and has $\Sc\geq0$ outside a compact set,
then $g\leq1$.
\end{mainA}

\subsection*{Proof outline for Theorem A}
Suppose $g\geq2$. After truncation, $\Sc\geq0$ on the entire end.
We fix its inner boundary $S$ and take a nested exhaustion by compact
connected regions $W_s$ with connected exterior and boundary
$S\sqcup T_s$. Let $u_s$ be harmonic on $W_s$ with values $1$ on $S$
and $0$ on $T_s$. The proof rests on a quantitative estimate for the
decrease of the capacity
\[
 P(s)=\int_{W_s}|\gr u_s|^2\dd V .
\]
For regular $s$ the outer boundary $T_s$ lies in the level $\{\rho=s\}$
of a smoothed distance function with $|\gr\rho|\leq2$. Comparing
the energies on $W_{s-h}$ and $W_s$ over a thin inner collar of $T_s$
yields
\begin{equation}\label{eq:road}
 \liminf_{h\downarrow0}\frac{P(s-h)-P(s)}{h}
 \ \geq\ \frac12\int_{T_s}|\gr u_s|^2\dd A .
\end{equation}
The key estimate is a uniform positive lower bound for the right-hand
side of \eqref{eq:road}.

Comparison on a fixed collar of $S$ gives an upper bound for the
corresponding integral on $S$. For fixed $s$, the two integrals
are the endpoint values of
\[
 F(t)=\int_{\{u_s=t\}}|\gr u_s|^2\dd A,\qquad
 F(0)=\int_{T_s}|\gr u_s|^2\dd A,\quad
 F(1)=\int_S|\gr u_s|^2\dd A .
\]
Section~\ref{sec:sep} shows that each regular level is connected and
has genus at least $g$. Gauss--Bonnet therefore contributes the
positive term $4\pi(g-1)$ to a lower bound for $F''$. In
Section~\ref{sec:estimate} we prove the bound in distributions and
show that a mollification $G$ of $F$ satisfies
\[
 G''\geq 1+\frac{3(G')^2}{4G}.
\]
Convexity of $G(t)-t^2/2$ gives a quadratic lower bound for
$G(a)+G(a+h)$ in terms of $h$, where $a$ is the left endpoint
of the mollified interval. Convexity of $G^{1/4}$ bounds $G(a+h)$
from above in terms of the endpoint values. Combining
these estimates before removing the mollifier yields
$F(1)\leq B^4\Longrightarrow F(0)\geq c(B)>0$, independently of $s$.

Section~\ref{sec:exhaust} constructs the exhaustion and proves
\eqref{eq:road} for almost every $s$. Integrating the nonnegative
difference quotients gives $P(a)\geq (b-a)c(B)/2$ for arbitrarily
large regular $b$ and fixed regular $a$, a contradiction.

\subsection*{Classification}
The classification requires strict positivity throughout the interior,
with no uniform positive lower bound. Connected sums are taken along
balls in the interiors of the summands.

\begin{mainB}
Let $N$ be a compact connected orientable three-manifold with nonempty
boundary and put $M=\Int N$. The following are equivalent.
\begin{enumerate}
\item[$\mathrm{(i)}$] $M$ admits a complete metric of positive scalar curvature.
\item[$\mathrm{(ii)}$] There is a diffeomorphism
\begin{equation}\label{eq:sum}
 N\ \cong\ P\ \#\ \big(\mathop{\#}\limits^{s}D^3\big)
       \ \#\ \big(\mathop{\#}\limits^{t}(S^1\times D^2)\big),
\end{equation}
where $s,t\geq0$, $s+t>0$, and $P$ is a finite connected sum of
spherical space forms and copies of $S^2\times S^1$.
An empty closed sum means $S^3$, and zero copies are omitted.
\end{enumerate}
In particular $s$ and $t$ are the numbers of spherical and toroidal
boundary components, respectively.
\end{mainB}

Theorem~A restricts the boundary components to spheres and tori.
To determine the summands of $N$, we use the obstruction of Gromov
and Lawson \cite[Theorem~8.4 and Remark~8.5]{GL83} twice.
In Section~\ref{sec:top} it forces every boundary torus to compress,
and prime decomposition then identifies one solid torus for each
torus and one ball for each sphere.
In Section~\ref{sec:obs} the same obstruction in finite covers excludes
closed irreducible summands with infinite fundamental group.
The converse follows from the existence results for the individual
summands and Dodziuk's local connected sum theorem \cite{Dod}.

\subsection*{Related work}
Chodosh, Lai and Xu \cite{CLX} obtain the handlebody genus bound
for positive scalar curvature under bounded geometry. For handlebody interiors Lott
\cite[Theorem~1]{Lott} allows nonnegative scalar curvature outside a
compact set and imposes a quantitative area growth condition on
surfaces exiting the end. Yan and Zhu \cite{YanZhu} use harmonic
levels and gradient estimates under additional regularity hypotheses.
Theorem A requires neither bounded geometry nor an area bound.

The closest comparison is with the proof of You and Zhang
\cite[Sections~3--4]{YouZhang}. They use a filled exhaustion and
relate an integral of the squared normal derivative of a Dirichlet
Green function to the variation of its Robin constant. We use the
same type of exhaustion. Prescribing the value $1$ on a fixed inner
surface allows us to work entirely in the part of the end where the
scalar curvature is nonnegative. The quantity that varies with the
outer boundary is then the capacity $P(s)$. The comparison of two
nested regions gives the one-sided estimate \eqref{eq:road} without
differentiating a family of harmonic functions. For the level set
method we draw on Stern \cite{Stern} and Bray, Kazaras, Khuri and
Stern \cite{BKKS}. See also Munteanu and Wang \cite{MW} for related
gradient estimates.

\section{The topology of harmonic level surfaces}\label{sec:sep}
After truncating and reparametrizing the end, assume that $\Sc\geq0$
on $E$ and write $S=\Sigma_g\times\{0\}$. For now we work on just
one compact connected smooth region $W$ containing a collar of $S$.
Assume that $\partial W=S\sqcup T$ with $T$ nonempty and connected
and that $E\setminus W$ is connected. Let $u$ solve
\begin{equation}\label{eq:dir}
 \Delta u=0\quad\text{in }\Int W,\qquad u|_S=1,\qquad u|_T=0,
 \qquad \Delta=\operatorname{div}\gr .
\end{equation}
The solution is smooth up to the boundary and $0<u<1$ in the
interior. The Hopf boundary lemma gives $|\gr u|>0$ on $\partial W$.

To use Gauss--Bonnet we need an upper bound for the Euler
characteristic of the \emph{whole} regular level $Y_t=u^{-1}(t)$.
A component of large genus would not suffice if other components
could be spheres. We use the following separation argument twice,
first for $Y_t$ and later for the outer boundaries of the exhaustion.
A tail of $E$ means a subset $\Sigma_g\times[R,\infty)$.

\begin{lemma}\label{lem:mv}
Suppose a nonempty closed smooth surface $Y\subset\Int E$ separates
$E$ into two connected regions with closures $A,B$ and common
boundary in $E$ equal to $Y$. If $S\subset A$ and $B$ contains a
tail, then $Y$ is connected and $H_1(Y;\R)\to H_1(E;\R)$ is onto.
In particular $\chi(Y)\leq 2-2g$.
\end{lemma}
\begin{proof}
Use real coefficients. Both $A$ and $B$ contain a product slice,
so each maps onto $H_1(E)$ in degree one. Reduced Mayer--Vietoris,
applied after thickening along $Y$, gives $\widetilde H_0(Y)=0$.
For any $z\in H_1(E)$ choose lifts $a\in H_1(A)$ and $b\in H_1(B)$.
Then $(a,-b)$ lies in the kernel of the sum of the inclusion maps.
By exactness it comes from a class on $Y$ mapping to $z$ in $E$.
Thus $b_1(Y)\geq 2g$, and the two-sided surface $Y$ is orientable,
so $\chi(Y)=2-b_1(Y)\leq2-2g$.
\end{proof}

\begin{lemma}\label{lem:level}
For each regular value $0<t<1$, the surface $Y_t$ is connected and
$\chi(Y_t)\leq 2-2g$.
\end{lemma}
\begin{proof}
Every component of $\{u>t\}$ meets $S$. Otherwise its boundary
would lie in $Y_t$ and $u$ would attain a maximum greater than $t$
in the interior, contrary to the maximum principle. Since $S$ is
connected, so is $\{u>t\}$. Applying the same argument to $1-u$
and $T$ gives connectedness of $\{u<t\}$. Regularity of the level
identifies the corresponding weak inequalities with the closures.
The exterior attaches along $T$, so Lemma~\ref{lem:mv} applies to
\[
 A=\{u\geq t\},\qquad B=\{u\leq t\}\cup\overline{E\setminus W}.\qedhere
\]
\end{proof}

In particular, writing $K$ for the intrinsic Gauss curvature of
$Y_t$, we have at every regular value
\begin{equation}\label{eq:top}
 -\int_{Y_t}K\dd A=-2\pi\chi(Y_t)\geq4\pi(g-1).
\end{equation}
This is the only topological input to the estimate in the next section.

\section{From the fixed boundary to the moving boundary}\label{sec:estimate}
Keep $W$ fixed. We will use \eqref{eq:top} to show that an $L^2$ bound
on the gradient at $S$ prevents the squared gradient integral at
$T$ from becoming arbitrarily small. Put $f=|\gr u|$ and set
\[
 F(t)=\int_{Y_t} f^2\dd A,\qquad
 F(0)=\int_T f^2\dd A,\qquad F(1)=\int_S f^2\dd A .
\]
Set $F=0$ at interior critical values. They form a null set
by Sard's theorem, and coarea gives
\begin{equation}\label{eq:coarea}
 \int_0^1 F(t)\dd t=\int_W f^3\dd V<\infty.
\end{equation}
Thus $F\in L^1(0,1)$ and $F>0$ almost everywhere. At both endpoints
$F$ is continuous from within $[0,1]$. Indeed, the flow of
$\gr u/f^2$ at $T$ and the reverse flow at $S$ give collars
parametrized by $u$. These collars contain the entire nearby levels
since $u$ stays away from $0$ and $1$ on their compact complement.

\begin{prop}\label{prop:uniform}
Suppose $g\geq2$. For any $B\geq1$ we have
\begin{equation}\label{eq:bound}
             F(1)\leq B^4\quad\Longrightarrow\quad F(0)\geq(16B^2)^{-4}.
\end{equation}
\end{prop}

The proof has two ingredients. The Gauss equation places the
curvature term in \eqref{eq:top} in a differential inequality for
$F$. A sharp coefficient in the Hessian estimate gives a second
convexity inequality, which turns the curvature bound into a
comparison between the two endpoints.

\subsection{The level set identity}
We use the convention that the unit sphere has sectional curvature
one. On $\Omega=\{f>0\}\cap\Int W$ put $\nu=\gr u/f$ and
$n=\partial_\nu f$. In an orthonormal frame with third vector $\nu$
write
\[
 H=\Hess u=\begin{pmatrix}A&b\\ b^{\mathsf T}&n\end{pmatrix},
 \qquad \operatorname{tr}A=-n,\qquad
 |\gr f|^2=|b|^2+n^2 .
\]
Indeed differentiating $f^2$ gives $X(f)=H(X,\nu)$.
The trace vanishes by harmonicity. The two eigenvalues of $A$ have
sum $-n$, so the sum of their squares is at least $n^2/2$. Thus
\begin{equation}\label{eq:kato}
 |H|^2=|A|^2+2|b|^2+n^2
 \geq \tfrac32 n^2+2|b|^2\geq\tfrac32|\gr f|^2 .
\end{equation}
Let $K$ be the intrinsic Gauss curvature of the local level surface.
The second fundamental form with normal $\nu$ is $A/f$ up to an
overall sign. With $R=\Sc$, the Gauss equation and Bochner formula give
\begin{align*}
 K &= R/2-\Ric(\nu,\nu)+(\det A)/f^2,\\
 f\Delta f &= |H|^2-|\gr f|^2+f^2\Ric(\nu,\nu).
\end{align*}
Eliminating $\Ric(\nu,\nu)$ leaves the Hessian contribution
$|A|^2+|b|^2+\det A$. Using $2\det A=n^2-|A|^2$ gives the harmonic level set
identity \cite{Stern,BKKS}
\begin{equation}\label{eq:stern}
 \Delta f=\frac{|H|^2}{2f}+\frac R2 f-fK .
\end{equation}
For any constant $\lambda\in\R$, use $R\geq0$,
\eqref{eq:kato} and $(n-\lambda f^2)^2\geq0$ to obtain
\begin{equation}\label{eq:square}
 \Delta f\geq\tfrac32\lambda f n-\tfrac34\lambda^2 f^3-fK .
\end{equation}

The coefficient $3/4$ comes from the term $3n^2/(4f)$ in the
lower bound for $|H|^2/(2f)$. Keeping $\lambda$ constant lets us
pass through critical levels before optimizing the square.

\subsection{The inequality across critical levels}
Formally, multiplying \eqref{eq:square} by $\varphi(u)$ and integrating
turns $\Delta f$ into $F''$ and $fn$ into $F'$. The difficulty is that
$f$ may fail to be smooth where $\gr u=0$, and the curvature term
has no pointwise sign.

\begin{lemma}\label{lem:weak}
Suppose $g\geq2$. For every constant $\lambda\in\R$ and every
nonnegative $\varphi\in C^\infty_c(0,1)$,
\begin{equation}\label{eq:weak}
 \int_0^1 F\varphi''\dd t
 \ \geq\ 4\pi(g-1)\int_0^1\varphi\dd t
  -\tfrac32\lambda\int_0^1 F\varphi'\dd t
  -\tfrac34\lambda^2\int_0^1 F\varphi\dd t .
\end{equation}
\end{lemma}
\begin{proof}
For $\delta>0$ write $f_\delta=(f^2+\delta^2)^{1/2}$. Compactness
gives $\Ric\geq-C_W\,g_W$ for the metric $g_W$ of this particular
region. Bochner's formula gives everywhere in the interior
\[
 \Delta f_\delta=
 \frac{|H|^2+\Ric(\gr u,\gr u)}{f_\delta}
 -\frac{|H(\gr u,\cdot)|^2}{f_\delta^3}\geq -C_W f.
\]
Indeed the two Hessian terms together are at least
$\delta^2|H|^2/f_\delta^3$. At points of $\{f=0\}$ the expression
is nonnegative. Since $\varphi(u)$ has compact support in $\Int W$,
Green's identity, harmonicity, dominated convergence and coarea give
\begin{align*}
 \lim_{\delta\downarrow0}\int_W\varphi(u)\Delta f_\delta\dd V
 &=\lim_{\delta\downarrow0}\int_W f_\delta f^2\varphi''(u)\dd V\\
 &=\int_W f^3\varphi''(u)\dd V=\int_0^1F\varphi''\dd t .
\end{align*}
Apply Fatou's lemma after adding $C_W\varphi(u)f$ to the integrand
on the left. On $\Omega$ we have smooth local convergence, while on
the critical set the lower limit is nonnegative. Consequently
\begin{equation}\label{eq:fatou}
 \int_0^1 F\varphi''\dd t\ \geq\
              \int_\Omega\varphi(u)\Delta f\dd V .
\end{equation}
The negative part on the right is integrable by the lower bound,
so the finite left side also bounds the integral of the positive
part after adding the integral of the negative part.

We next justify integration of the signed curvature term. On $\Omega$,
\eqref{eq:kato} and Bochner's formula give
\[
 0\leq\frac{|H|^2}{3f}
 \leq\frac{|H|^2-|\gr f|^2}{f}
 =\Delta f-f\Ric(\nu,\nu).
\]
Both terms on the right are integrable with weight $\varphi(u)$.
Equation~\eqref{eq:stern} now gives
$\int_\Omega\varphi(u)f|K|\dd V<\infty$. Hence coarea
and \eqref{eq:top} give
\begin{align}
 -\int_\Omega\varphi(u)fK\dd V
 &=-\int_{\text{regular }t\in(0,1)}\varphi(t)\,2\pi\chi(Y_t)\dd t
 \ \geq\ 4\pi(g-1)\int_0^1\varphi\dd t .\label{eq:gb}
\end{align}
Here absolute integrability allows us to discard the preimage in
$\Omega$ of the critical values by coarea, without any assumption
on the size of the critical set.

Finally, integrate the divergence of $\varphi(u) f_\delta\gr u$.
This yields
\[
 \int_W\varphi(u)\pair{\gr f_\delta}{\gr u}\dd V
             =-\int_W \varphi'(u) f_\delta f^2\dd V .
\]
The left integrand vanishes on the critical set and
$|\gr f_\delta|\leq |H|$. Dominated convergence on both sides and
coarea therefore give
\begin{equation}\label{eq:first}
 \int_\Omega \varphi(u) f n\dd V=-\int_0^1 F\varphi'\dd t .
\end{equation}
Insert \eqref{eq:square} in \eqref{eq:fatou}, using
\eqref{eq:gb}, \eqref{eq:first} and coarea for the $f^3$ term.
\end{proof}

\subsection{Two convexity inequalities}
\begin{proof}[Proof of Proposition~\ref{prop:uniform}]
Take a smooth nonnegative function $\eta$ supported in $(-1,1)$
with integral one and set $\eta_\eps(t)=\eps^{-1}\eta(t/\eps)$.
For $0<\eps<1/4$ let
\[
 G(z)=\int_0^1\eta_\eps(t-z)F(t)\dd t,\qquad
                2\eps\leq z\leq1-2\eps .
\]
This function is smooth in a neighborhood of the indicated interval
and strictly positive there, since $F>0$ almost everywhere in $(0,1)$.
Use $\varphi(t)=\eta_\eps(t-z)$ in \eqref{eq:weak}. The first derivative
in $z$ has the opposite sign to the first derivative in $t$. Since
$4\pi(g-1)\geq1$,
\[
 G''(z)\geq 1+\tfrac32\lambda G'(z)-\tfrac34\lambda^2G(z).
\]

The estimate holds at a fixed $z$ for \emph{every constant} $\lambda$.
Only now choose $\lambda=G'(z)/G(z)$. It follows that
\begin{equation}\label{eq:Q}
 G''\geq 1+\frac{3(G')^2}{4G},
 \qquad
 (G^{1/4})''=\frac{1}{4G^{3/4}}
 \left(G''-\frac{3(G')^2}{4G}\right)>0 .
\end{equation}
Thus $G-z^2/2$ and $G^{1/4}$ are both convex. The first convexity
forces a quadratic separation from the chord. The second will
bound the fourth root by a chord joining the endpoints.

Write $a=2\eps$, $b=1-2\eps$ and fix $0<\theta<1$.
Set $x=a+\theta(b-a)$. Midpoint convexity on $[a,x]$ gives
\[
 G(a)+G(x)\geq 2G((a+x)/2)+(x-a)^2/4
                 \geq \theta^2(b-a)^2/4 .
\]
On the other hand, convexity on $[a,b]$ gives
$G(x)^{1/4}\leq (1-\theta)G(a)^{1/4}+\theta G(b)^{1/4}$.
Substitute this upper bound for $G(x)$ \emph{before} taking any
limits. The averages $G(a),G(b)$ converge to $F(0),F(1)$ since
their supports lie within $3\eps$ of the respective endpoints and
the traces are continuous. Consequently
\begin{equation}\label{eq:endpoint}
 \frac{\theta^2}{4}
 \leq F(0)+\big((1-\theta)F(0)^{1/4}
                         +\theta F(1)^{1/4}\big)^4 .
\end{equation}
No value of $F$ at an interior singular level is needed.

If a sequence had $F(0)\to0$ with $F(1)\leq B^4$, then
\eqref{eq:endpoint} would give $\theta^2/4\leq B^4\theta^4$ for
every $\theta\in(0,1)$. For an explicit bound set $\theta=(16B^2)^{-1}$. If
$F(0)^{1/4}<\theta$, both terms on the right of \eqref{eq:endpoint}
are at most $(2B\theta)^4=\theta^2/16$. Their sum would be at most
$\theta^2/8$, a contradiction. This proves \eqref{eq:bound}.
\end{proof}

\section{Energy decay along an exhaustion}\label{sec:exhaust}
We now let the outer boundary vary. Two features of the exhaustion
are essential. The exterior must stay connected so that
Proposition~\ref{prop:uniform} applies, and an increment in the
parameter must give a definite lower bound on the distance travelled
by the boundary. The product coordinate need not have the latter
property.

\subsection{A parameter controlled by distance}
Cap $S$ with a compact handlebody and extend the metric smoothly
over the cap. Every divergent curve eventually lies in $E$, so the
resulting manifold is complete. No curvature condition on the cap is
needed. By Hopf--Rinow the distance $v$ from a fixed point is proper.

We use the smoothing theorem of Azagra, Ferrera, L\'opez-Mesas and
Rangel \cite[Theorem~1]{AFLR}. On a separable Riemannian manifold
a Lipschitz function can be approximated to any prescribed uniform
accuracy by a smooth function with arbitrarily small increase of its
Lipschitz constant. Apply this to $v$ with error less than $1/2$
and Lipschitz constant at most $2$. Restricting to the closed subset
$E$ gives a proper smooth function $\rho$ bounded below with
\begin{equation}\label{eq:speed}
                       |\gr\rho|\leq L,\qquad L=2.
\end{equation}
Fix $d>0$, put $W_*=\Sigma_g\times[0,d]$, and choose $a_0>\max_{W_*}\rho$.
Let $\mathcal R$ consist of the regular values of $\rho$ in
$(a_0,\infty)$. It has full measure by Sard's theorem and is open
because $\rho$ is proper and the critical set is closed. All levels
in question avoid $S$.

\subsection{Filling the bounded complementary components}
A regular sublevel may have several boundary components facing
bounded complementary regions. Following the idea of \cite[Section~3]{YouZhang},
we retain only the boundary facing infinity.

\begin{lemma}\label{lem:fill}
For $s\in\mathcal R$ let $K_s$ be the component of $\{\rho\leq s\}$
containing $W_*$. The complement $E\setminus K_s$ has exactly one
component $U_s$ with noncompact closure. The sets
\[
                     W_s=E\setminus U_s,\qquad T_s=\partial_E W_s
\]
have the following properties.
\begin{enumerate}
\item[$\mathrm{(a)}$] $W_s$ is a compact connected smooth region with
manifold boundary $S\sqcup T_s$. The surface $T_s$ is connected,
nonempty and contained in $\{\rho=s\}$. Its outward normal is
$\gr\rho/|\gr\rho|$.
\item[$\mathrm{(b)}$] For $r<s$ in $\mathcal R$, $W_r\subset W_s$ and
$T_r\cap T_s=\varnothing$. Every compact subset of $E$ eventually
lies in $W_s$.
\end{enumerate}
\end{lemma}
\begin{proof}
The regular sublevel is a compact smooth manifold with boundary,
so its component $K_s$ is compact with smooth relative frontier in
$\{\rho=s\}$. A tail disjoint from $K_s$ is contained in a single
complementary component $U_s$. Every other component is contained
in the same compact initial product slab. In particular $W_s$ is a
closed subset of that slab.

Each complementary component has closure meeting $K_s$, by following
a path to $K_s$ up to its first contact. In a bicollar of any
connected component of the relative frontier of $K_s$, the exterior
half is connected. It therefore belongs to just one complementary
component. Conversely the boundary of each complementary component
lies in the frontier of $K_s$, since components of the open set
$E\setminus K_s$ are both open and relatively closed there. There are only finitely many frontier components.
Filling the complementary components other than $U_s$ thus gives
a connected region whose remaining frontier consists of entire
smooth frontier components of $K_s$. Near this frontier the region
is on the sublevel side. It is nonempty with nonempty frontier
because $W_s$ contains $S$ and misses a tail. Lemma~\ref{lem:mv}
applied to $W_s$ and $\overline{U_s}$ proves connectedness of $T_s$.

For $r<s$ the connected subset $K_r$ of $\{\rho\leq s\}$ meets
$W_*$, hence lies in $K_s$. Since $U_s$ is connected, avoids $K_r$
and contains a tail, $U_s\subset U_r$. The two frontiers are on
distinct levels. Finally a compact subset lies in a compact connected
product slab containing $W_*$, which lies in $K_s$ once $s$ exceeds
the maximum of $\rho$ on that slab.
\end{proof}

\subsection{Uniform control at the fixed boundary}
Let $u_s$ solve \eqref{eq:dir} on $W_s$, and let $u_*$ be the
corresponding solution on $W_*$, with outer value zero at height $d$.
On $W_*$ the maximum principle gives $u_*\leq u_s\leq1$, with
equality at $S$. If $\mathbf n$ is the inward unit normal at $S$, then
$\partial_{\mathbf n}u_*\leq\partial_{\mathbf n}u_s\leq0$ there.
Indeed, $u_s-u_*$ is nonnegative and vanishes on $S$, so its
inward derivative is nonnegative. Tangential derivatives vanish. Consequently
$|\gr u_s|=-\partial_{\mathbf n}u_s\leq
-\partial_{\mathbf n}u_*=|\gr u_*|$ on $S$. Thus a single number
\[
 B=\max\left\{1,\left(\int_S|\gr u_*|^2\dd A\right)^{1/4}\right\}
\]
satisfies $\int_S|\gr u_s|^2\dd A\leq B^4$ for all $s\in\mathcal R$.
For the rest of this section suppose $g\geq2$. By
Proposition~\ref{prop:uniform},
\begin{equation}\label{eq:uniform}
 A_s:=\int_{T_s}|\gr u_s|^2\dd A\ \geq\ c:=(16B^2)^{-4}>0 .
\end{equation}

\subsection{Comparing two capacities}
Define $P(s)=\int_{W_s}|\gr u_s|^2\dd V$ for $s\in\mathcal R$.
The lower bound \eqref{eq:uniform} concerns a surface integral.
We now relate it to the change in this volume integral.

\begin{lemma}\label{lem:two}
If $r<s$ are regular parameters, then
\begin{equation}\label{eq:energy}
 P(r)-P(s)=\int_{W_r}|\gr(u_r-u_s)|^2\dd V+
             \int_{W_s\setminus W_r}|\gr u_s|^2\dd V .
\end{equation}
In particular $P$ is nonincreasing.
\end{lemma}
\begin{proof}
Since $u_s$ is harmonic on $W_r$ and $u_r$ vanishes on $T_r$,
Green's identity on $W_r$ and then on $W_s$ gives
\[
 \int_{W_r}\pair{\gr u_r}{\gr u_s}\dd V
  =\int_S\partial_\eta u_s\dd A
  =\int_{W_s}|\gr u_s|^2\dd V=P(s).
\]
The outward normals $\eta$ on $S$ agree. Expanding the first
square in \eqref{eq:energy} now proves the identity.
\end{proof}

\subsection{A one-sided bound for the rate of decrease}
The second term in \eqref{eq:energy} involves only $u_s$. To bound
it from below we need only a thin collar inside $T_s$. Because we
filled complementary regions, a point with $\rho>s-h$ might still
belong to $W_{s-h}$. The crucial step is to connect each point of
the collar to infinity while avoiding $K_{s-h}$.

\begin{lemma}\label{lem:strip}
For every $s\in\mathcal R$,
\[
 \liminf_{h\downarrow0}\frac{P(s-h)-P(s)}{h}
 \ \geq\ \int_{T_s}\frac{|\gr u_s|^2}{|\gr\rho|}\dd A
 \ \geq\ c/L .
\]
\end{lemma}
\begin{proof}
Fix $s$. For all sufficiently small positive $h$, $s-h\in\mathcal R$.
By compactness, the local flow $\Phi_\tau$ of $\gr\rho/|\gr\rho|^2$ exists on a common
time interval around zero for points of the compact surface $T_s$.
There $\rho(\Phi_\tau x)=s+\tau$. It defines a smooth collar, since
the vector field is transverse, the value of $\rho$ determines $\tau$
and the flow is injective at each fixed time. After shrinking this
interval, the positive side is in $U_s$ and the negative side in $K_s$.

For $x\in T_s$ and $0<\tau<h$ the point $\Phi_{-\tau}x$ belongs
to $W_s$. Follow the flow forward from this point to a point just
outside $W_s$. The resulting path stays in $\{\rho>s-h\}$ and
therefore avoids $K_{s-h}$. Its endpoint lies in $U_s\subset U_{s-h}$,
so the entire path lies in $U_{s-h}$. This proves
\[
 \{\Phi_{-\tau}x:x\in T_s,\ 0<\tau<h\}\subset W_s\setminus W_{s-h}.
\]

Write the volume element of $(x,\tau)\mapsto\Phi_{-\tau}x$ as
$J(x,\tau)\dd A_s(x)\dd\tau$, where $\mathrm dA_s$ is area on $T_s$.
At time zero the tangential differential is the identity and the
velocity is normal with length $1/|\gr\rho(x)|$. Thus
$J(x,0)=1/|\gr\rho(x)|$. By \eqref{eq:energy},
\[
 \frac{P(s-h)-P(s)}h\geq
 \frac1h\int_0^h\int_{T_s}|\gr u_s|^2(\Phi_{-\tau}x)
                          J(x,\tau)\dd A_s(x)\dd\tau .
\]
The integrand is continuous on a fixed compact collar up to
$\tau=0$. Taking the limit in these averages gives the first
inequality, and \eqref{eq:speed} and \eqref{eq:uniform} give the
second.
\end{proof}

\subsection{Completion of the proof of Theorem A}
The topology of the regions can change at critical values of $\rho$.
Monotonicity lets us integrate the one-sided estimate without any
regularity of the family across such values.

\begin{proof}[Proof of Theorem A]
Choose $a\in\mathcal R$. Choose $b\in\mathcal R$ with
$b-a>LP(a)/c$, possible since $\mathcal R$ has full measure.

For $a\leq t\leq b$ put
\[
 p(t)=\sup\{P(r):r\in\mathcal R,\ t\leq r\leq b\}.
\]
The set is nonempty because it contains $P(b)$. Monotonicity of
$P$ on the regular parameters shows that $p=P$ at every such
parameter. Thus $p$ is a measurable nonincreasing extension and
$0\leq p\leq P(a)$. For $0<h<b-a$ put
\[
 D_h(s)=
 \begin{cases}
  (p(s-h)-p(s))/h,&a+h\leq s\leq b,\\
  0,&a\leq s<a+h.
 \end{cases}
\]

These functions are nonnegative. Changing variables in the first
integral leaves only the two endpoint intervals, giving
\[
 \int_a^b D_h(s)\dd s
  =\frac1h\left(\int_a^{a+h}p(s)\dd s-\int_{b-h}^{b}p(s)\dd s\right)
  \leq P(a).
\]
For every $s\in(a,b)\cap\mathcal R$ the shifted parameter $s-h$ is
regular for all sufficiently small $h$. By Lemma~\ref{lem:strip}
the lower limit of $D_h(s)$ is at least $c/L$. Fatou's lemma along
any sequence $h_j\downarrow0$ gives
\[
 (b-a)\frac cL\leq \int_a^b\liminf_{j\to\infty}D_{h_j}(s)\dd s
 \leq \liminf_{j\to\infty}\int_a^b D_{h_j}(s)\dd s\leq P(a),
\]
contrary to the choice of $b$.
\end{proof}

\section{Boundary components and prime factors}\label{sec:top}
Assume that $M=\Int N$ carries a complete metric of strictly positive
scalar curvature. We first determine all the prime factors with
boundary. The closed factors will be treated in Section~\ref{sec:obs}.

\begin{prop}\label{prop:reduction}
Every component of $\partial N$ is a sphere or a torus. If there
are $s$ spheres and $t$ tori, then for some closed oriented
three-manifold $P$,
\[
 N\cong P\#(\mathop{\#}\limits^s D^3)
         \#(\mathop{\#}\limits^t(S^1\times D^2)).
\]
\end{prop}

For each component $F$ of $\partial N$, a collar gives a closed
subset $F\times(0,d]$ of $M$ diffeomorphic to $F\times[0,\infty)$.
A curve escaping every compact set in this end also escapes every
compact set of $M$, since the end is closed in $M$. Completeness
therefore allows us to apply Theorem A. As $F$ is orientable, it
is a sphere or a torus.

\subsection{Why the boundary tori compress}
We use the following form of the Gromov--Lawson obstruction both
here and in the next section. The second assertion of their
Theorem~8.4 is essential, since we have no uniform positive lower
bound on scalar curvature.

\begin{lemma}[Gromov--Lawson {\cite[Definition~8.2, Theorem~8.4 and Remark~8.5]{GL83}}]\label{lem:gl}
Let $X$ be a connected oriented three-manifold without boundary.
If a cover of $X$ contains an embedded closed connected surface with
infinite fundamental group whose inclusion is $\pi_1$-injective, then
every complete metric on $X$ with nonnegative scalar curvature is flat.
\end{lemma}

Indeed the metric lifts to a complete metric on the covering component
containing the surface. Flatness there descends by local isometry.

If a boundary torus $F$ were $\pi_1$-injective in $N$, pushing it
slightly into $M$ would give a $\pi_1$-injective torus in $M$.
Lemma~\ref{lem:gl} would force the given metric to be flat. Hence
\begin{equation}\label{eq:kernel}
 \ker\big(\pi_1(F)\longrightarrow\pi_1(N)\big)\ne 1
 \qquad\text{for every torus component }F\subset\partial N .
\end{equation}

\subsection{Locating a compression in a prime factor}
\begin{proof}[Proof of Proposition~\ref{prop:reduction}]
Cap the spherical boundary components by balls to obtain $\widehat N$.
This preserves the fundamental group, and removing the caps amounts
to summing with $s$ balls. Thus
\[
 \pi_1(N)\cong\pi_1(\widehat N),\qquad
 N\cong\widehat N\#(\mathop{\#}\limits^s D^3).
\]
Apply prime decomposition to $\widehat N$
\cite[Theorem~1.2.1]{AFW}. Each boundary torus $F$ lies on a single
prime $Q$. Since $\pi_1(Q)$ embeds as a free factor of
$\pi_1(\widehat N)$, the kernel in \eqref{eq:kernel} is already
nontrivial in the map $\pi_1(F)\to\pi_1(Q)$. No metric on $Q$
is needed for this inference.

The prime $Q$ is irreducible, since the only orientable reducible
prime without spherical boundary is $S^2\times S^1$
\cite[Lemma~3.13]{Hempel}. By the loop theorem \cite[I.1]{Jaco},
$F$ has a compressing disk in $Q$. A regular neighborhood of $F$
and this disk has a single interior frontier, the sphere obtained
by compressing $F$. It bounds a ball on the side away from $F$.
Reversing the compression exhibits $Q$ as a ball with a
single $1$-handle, hence as a solid torus \cite[Remark~A.3.2]{Geo}.
In particular $Q$ has no other boundary component. This accounts
for exactly $t$ solid tori. The remaining primes form the closed
sum $P$.
\end{proof}

\section{Closed factors and completion of the classification}\label{sec:obs}
By elliptization \cite{Geo}, the closed primes of $P$ with finite
fundamental group are spherical space forms. Among the remaining
primes, those other than $S^2\times S^1$ are irreducible. We will
exclude them by applying Lemma~\ref{lem:gl} in a cover of $M$.
This avoids restricting the metric to a punctured summand, where
it need not be complete.

\begin{lemma}[Virtual incompressibility]\label{lem:vh}
Let $Q$ be a closed connected orientable irreducible three-manifold
with infinite fundamental group. Some connected finite cover of $Q$
contains a smooth embedded closed connected surface of positive
genus whose inclusion is injective on fundamental groups.
\end{lemma}
\begin{proof}
\begin{enumerate}
\item By the torus decomposition and geometrization
\cite[Ch.~1]{AFW}, \cite{Geo}, either $Q$ already contains an
incompressible torus or $Q$ is Seifert fibred or hyperbolic.
In the first case take the identity covering.
\item In the hyperbolic case Agol's virtual Haken theorem
\cite{Agol} gives a finite cover containing an embedded two-sided
incompressible surface of positive genus.
\item In the Seifert case we use the classical finite covering
description \cite[Ch.~1]{AFW}. A closed orientable irreducible
Seifert manifold with infinite fundamental group has a finite cover
which is a circle bundle over a closed orientable surface of genus
at least one. Indeed, in this case the base orbifold is Euclidean or
hyperbolic. Pass to an orientable surface cover of the orbifold and
pull back the fibration, removing the exceptional fibres. The total
space is orientable, so the fibres can be oriented.

Choose a nonseparating simple closed curve on the base. Its inverse
image is a torus. The fibre injects on fundamental groups by the
homotopy exact sequence, since the base has $\pi_2=0$. A loop on
the torus which is null-homotopic in the total space projects to a
null-homotopic power of the base curve. The curve has infinite order,
so that power is zero. The loop is therefore a fibre power and is
itself trivial in the torus group.
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Theorem B, $\mathrm{(i)}\Rightarrow\mathrm{(ii)}$]
Suppose a closed irreducible prime $Q$ of $P$ has infinite
fundamental group. By Lemma~\ref{lem:vh} choose a finite connected
cover $\pi:\widehat Q\to Q$ of degree $d$ and an incompressible
surface $Y\subset\widehat Q$ of positive genus. Taking interiors in
Proposition~\ref{prop:reduction} gives $M=Q\#Z$ for the interior
$Z$ of the remaining sum.

We recall how the cover extends over the sum
\cite[Remark~8.5]{GL83}. Choose an evenly covered summing ball in $Q$
disjoint from $\pi(Y)$, which has measure zero by Sard's theorem.
Remove the interiors of its $d$ lifts and attach a copy of $Z$ minus
an open ball to each new boundary sphere, lifting the gluing map.
This gives a $d$-sheeted cover of $M$. The punctured $\widehat Q$
retains its fundamental group, which embeds as a free factor in
the group of the cover. Thus $Y$ remains $\pi_1$-injective,
contradicting Lemma~\ref{lem:gl}. The only possible closed factors
are consequently spherical space forms and copies of $S^2\times S^1$.
\end{proof}

\begin{proof}[Proof of Theorem B, $\mathrm{(ii)}\Rightarrow\mathrm{(i)}$]
Taking interiors in \eqref{eq:sum} gives
\[
 M\cong P\ \#\ \big(\mathop{\#}\limits^s\R^3\big)
       \ \#\ \big(\mathop{\#}\limits^t(S^1\times\R^2)\big).
\]
The closed manifold $P$ admits a metric of positive scalar curvature
by \cite[Theorem~1.1]{BBMM}. The existence of complete metrics of
positive scalar curvature on $\R^3$ and $S^1\times\R^2$ is recalled
in \cite[\S1, p.~1]{Lott}.

Apply Dodziuk's local connected sum theorem
\cite[Theorem~1 in the arXiv version]{Dod} to the disjoint union of
two summands, with one point in each. In dimension at least three
the theorem preserves positive scalar curvature and leaves the metric
unchanged outside the two summing balls, with no uniform
lower bound required on the original scalar curvature. Completeness is preserved since a divergent curve eventually
avoids the compact gluing region and is then divergent in one of the
original complete manifolds. Finitely many applications give the assertion.
\end{proof}


\begin{thebibliography}{99}
\raggedright
\small
\setlength{\itemsep}{4pt}
\bibitem{Agol} I. Agol, \emph{The virtual Haken conjecture},
Doc. Math. \textbf{18} (2013), 1045--1087, with an appendix by
I. Agol, D. Groves and J. Manning.

\bibitem{AFW} M. Aschenbrenner, S. Friedl and H. Wilton,
\emph{3-Manifold Groups}, EMS, 2015.

\bibitem{AFLR}
D. Azagra, J. Ferrera, F. L\'opez-Mesas and Y. Rangel,
\emph{Smooth approximation of Lipschitz functions on Riemannian manifolds},
J. Math. Anal. Appl. \textbf{326} (2007), 1370--1378.
\href{https://doi.org/10.1016/j.jmaa.2006.03.088}{DOI}.

\bibitem{BBMM} L. Bessi\`eres, G. Besson, S. Maillot and F. C. Marques,
\emph{Deforming 3-manifolds of bounded geometry and uniformly positive
scalar curvature}, J. Eur. Math. Soc. \textbf{23} (2021), 153--184.
\href{https://doi.org/10.4171/JEMS/1008}{DOI}.

\bibitem{Geo} L. Bessi\`eres, G. Besson, M. Boileau, S. Maillot and
J. Porti, \emph{Geometrisation of 3-Manifolds}, EMS, 2010.

\bibitem{BKKS}
H. L. Bray, D. P. Kazaras, M. A. Khuri and D. L. Stern,
\emph{Harmonic functions and the mass of 3-dimensional asymptotically
flat Riemannian manifolds}, J. Geom. Anal. \textbf{32} (2022), article 184.
\href{https://doi.org/10.1007/s12220-022-00924-0}{DOI}.

\bibitem{CLX}
O. Chodosh, Y. Lai and K. Xu,
\emph{3-manifolds with positive scalar curvature and bounded geometry},
Comm. Pure Appl. Math. \textbf{79} (2026), 1299--1314.
\href{https://doi.org/10.1002/cpa.70029}{DOI}.

\bibitem{Dod}
J. Dodziuk, \emph{Gromov--Lawson tunnels with estimates},
in \emph{Analysis and Geometry on Graphs and Manifolds},
London Math. Soc. Lecture Note Ser. \textbf{461},
Cambridge University Press, 2020, 55--65.
\href{https://doi.org/10.1017/9781108615259.004}{DOI}.
\arxiv{1802.07472}.

\bibitem{GL83}
M. Gromov and H. B. Lawson, Jr.,
\emph{Positive scalar curvature and the Dirac operator on complete
Riemannian manifolds}, Publ. Math. IH\'ES \textbf{58} (1983), 83--196.
\href{https://doi.org/10.1007/BF02953774}{DOI}.

\bibitem{Hempel} J. Hempel, \emph{3-Manifolds}, Annals of Mathematics
Studies 86, Princeton University Press, 1976.

\bibitem{Jaco} W. Jaco, \emph{Lectures on Three-Manifold Topology},
CBMS 43, AMS, 1980.

\bibitem{Lott}
J. Lott, \emph{Remark about scalar curvature on certain noncompact
manifolds}, \arxiv{2601.02726}.

\bibitem{MW}
O. Munteanu and J. Wang,
\emph{Comparison theorems for 3D manifolds with scalar curvature bound},
Int. Math. Res. Not. IMRN \textbf{2023}, no. 3, 2215--2242.
\href{https://doi.org/10.1093/imrn/rnab307}{DOI}.

\bibitem{Stern}
D. L. Stern, \emph{Scalar curvature and harmonic maps to $S^1$},
J. Differential Geom. \textbf{122} (2022), 259--269.
\href{https://doi.org/10.4310/jdg/1669998185}{DOI}.

\bibitem{YanZhu}
Z. Yan and X. Zhu,
\emph{Topology of 3-manifolds with nonnegative scalar curvature and
positive harmonic functions}, \arxiv{2604.08285}.

\bibitem{YouZhang}
J. You and H. Zhang, \emph{Topological rigidity of contractible
3-manifolds and handlebody interiors under nonnegative scalar curvature},
\arxiv{2607.25015}.
\end{thebibliography}
\end{document}